\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{153347}
\definecolor{link}{HTML}{11625F}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={The second and third homology of discrete diffeomorphism groups},
 pdfauthor={Nuutti Kuosa},pdfsubject={Geometric topology}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\LL}{\mathcal L}
\newcommand{\TT}{\mathcal T}
\newcommand{\hofib}{\operatorname{hofib}}
\newtheorem{mainthm}{Theorem}

\newtheorem{mainprop}[mainthm]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{cor}[lemma]{Corollary}
\title{\vspace{-2em}\bfseries\LARGE\color{ink}
The second and third homology of discrete\\[2pt] diffeomorphism groups}
\author{Nuutti Kuosa}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
Let $G$ be the orientation-preserving diffeomorphism group of a
closed connected oriented smooth $n$-manifold or its identity
component. The comparison from the discrete group to the topological
group induces a surjection on third integral homology of classifying
spaces. In degree two it splits with kernel $\pi_{n+2}(F_n)$, where
$F_n$ is the smooth framed Haefliger space. We give a local coefficient
version and prove both results independently of the Haefliger--Thurston
conjecture by lifting one vertical tangent bundle. For $n\ge2$ we
consider two hypotheses from an unrefereed draft by Rshin2024.
We recall that the smooth bound implies injectivity in Nariman's
question. Assuming only the finite-order hypothesis for an integer
$r\ge2$, we show that the degree-two comparison on integral homology
for $C^r$ diffeomorphisms is injective exactly when $n>2(r-1)$.
\end{abstract}

\section{The comparison}
A smooth bundle over a closed oriented three-manifold need not carry
a flat structure. Can it be replaced, up to bordism, by a flat bundle?
Nariman considered this question and the closely related problem of
injectivity on second homology \cite[\S\S1.1--1.2]{Nar}. We show that
the bordism question has a positive answer and identify exactly what
remains to be computed for injectivity.

Let $M$ be a closed connected oriented smooth $n$-manifold, $n\ge1$. Choose either
$G_r=\Diff^r_+(M)$ or its identity component $G_r=\Diff^r_0(M)$,
with the $C^r$ topology, for $r\in\{1,2,\ldots,\infty\}$.
Write $G_r^\delta$ for the same group with the discrete topology and
\[
  \eta_r:BG_r^\delta\longrightarrow BG_r
\]
for the comparison. Omit the subscript at $r=\infty$.
All homology is integral unless coefficients are displayed.
Let $F_n^r$ denote the homotopy fiber of the normal map
$\nu_r:B\Gamma_n^{r,+}\to B\GL_n^+(\R)$ for oriented $C^r$
Haefliger structures, and set $F_n=F_n^\infty$.
The framed fiber agrees with that for all germs and the map to
$B\GL_n(\R)$. Indeed the orientation cover of the germ groupoid
carries an orientation at each object, transported by the arrows.
A fixed reflection identifies its negative objects with positive
ones, giving an equivalence with the oriented germ groupoid.
The derivative induces the corresponding pullback of the orientation
cover $B\GL_n^+(\R)\to B\GL_n(\R)$. Passing to these covers
preserves the homotopy fiber.

\begin{mainthm}\label{A}
For either choice of group and every $r\in\{1,2,\ldots,\infty\}$, the map $\eta_r$ induces
a surjection on $H_3$ and a split surjection on $H_2$. These assertions
hold with any local system on $BG_r$ and its pullback to $BG_r^\delta$.
\end{mainthm}

\begin{mainthm}\label{B}
In the smooth case there is a split exact sequence
\begin{equation}\label{eq:split}
 0\longrightarrow \pi_{n+2}(F_n)\longrightarrow H_2(BG^\delta)
 \xrightarrow{\eta_*} H_2(BG)\longrightarrow 0.
\end{equation}
For a local system $\LL$ on $BG$ with stalk $L$, replace the left
term by $\pi_{n+2}(F_n)\otimes_{\Z} L_{\pi_0G}$ and use $\eta^*\LL$
and $\LL$ on the two classifying spaces. Here $L_{\pi_0G}$ denotes
coinvariants. The splitting can be chosen naturally in $\LL$.
\end{mainthm}

In particular, for fixed $n$, integral injectivity for one $M$ and
one group choice is equivalent to injectivity for all $M$ and both
choices. The common condition is $(n+2)$-connectivity of $F_n$.
For $n=2$ this is precisely the smooth Haefliger--Thurston bound in
codimension two. In dimension one, Thurston's Godbillon--Vey
calculation gives a surjection $\pi_3(F_1)\to\R$ \cite{GV}, so
smooth integral injectivity fails for $M=S^1$. Theorems~\ref{A}
and~\ref{B} are independent of the conjectural bound.

\paragraph{Previous results.}
Nariman proved rational surjectivity on $H_3$ for the identity
component when $n\not\equiv1\pmod4$ and discussed removing the
congruence restriction \cite[Theorem~1.6 and Remark~1.7]{Nar}.
His proof already isolates the differential $d_3$ and studies
$S^1\times S^2$ integrally \cite[\S2.2]{Nar}. Surjectivity
in degree two is classical. For surfaces, see also
\cite[\S1.1]{Nar}. In particular, for closed oriented surfaces
of genus $g\ge4$, Nariman's earlier Theorem~3.13 and its proof
identify the kernel in degree two using a disk and $\pi_4(F_2)$.
His Theorem~3.17 proves the bordism assertion for $g\ge6$
\cite{Stable}. For smooth identity components and constant integral
coefficients, the transgression vanishing supplied by
\cite[Theorem~1.2]{K} gives $H_3$-surjectivity and the $H_2$
exact sequence by Nariman's argument \cite[\S2.2]{Nar}.
Here we give a uniform proof for both group choices and arbitrary local
coefficients. One section over the entire three-skeleton of the
Mather--Thurston model gives a splitting natural in the coefficients.
Smooth approximation supplies the surjection and splitting at all
positive integer regularities.

The companion manuscript \cite{KuosaSpheres} uses the same
Mather--Thurston model to detect characteristic classes of flat odd
sphere bundles by torus actions.

\section{The geometric input}\label{geometry}

We include a proof of the lifting theorem from the author's earlier
preprint \cite[Theorem~1.2]{K}, so no result from that preprint
is required. We adapt its projective construction and diagonal sign
argument to the degrees used below and identify the normal bundle
by deforming the derivative cocycle. Write $B=B\GL_n^+(\R)\simeq B\mathrm{SO}(n)$.

\begin{lemma}\label{project}
The real tautological plane bundle on $\mathbb{CP}^l$, plus
$l-1$ trivial real lines, is normal to a smooth Haefliger structure
of codimension $l+1$ for $l\ge1$.
\end{lemma}
\begin{proof}
For a unit representative $u$ of a line write $x_j=|u_j|^2$,
$x=(x_1,\ldots,x_l)$ and $x_0=1-\sum_{j=1}^l x_j$.
Take a smooth function $\chi$ on $\R$ that is zero on
$(-\infty,1/(2(l+1))]$ and positive above that threshold. Use
$f_j=\chi(x_j)/\sum_i\chi(x_i)$ on $\R^l$. The denominator is positive
because $\sum_i x_i=1$. Each support is contained in $\{x_j>0\}$.
In a small chart $a$ choose a smooth unit frame $u_a$ of the
tautological line. Choose real arguments $t_{aj}$ with
$(u_a)_j=|(u_a)_j|e(t_{aj})$, $e(t)=\exp(2\pi i t)$, for the
coordinates nonzero at the center. Shrink the chart so these
arguments exist and all omitted weights vanish on an ambient
neighborhood of its $x$-values. Set
\[
 b_a=\sum_j f_j(x)t_{aj},\qquad v_a=e(-b_a)u_a,\qquad
 z_a=e(b_a)\overline{(u_a)_l}.
\]
Take as local transverse maps $(x_1,\ldots,x_{l-1},z_a)$.
In particular $|z_a|^2=x_l$. On an overlap locally write
$u_b=e(c)u_a$. Then $t_{bj}-t_{aj}-c=N_j$ is locally constant
integral for each common index. Put $g(Y)=\sum_j N_j f_j(Y)$
over these indices. Thus $b_b-b_a=c+g(x)$, $v_b=e(-g(x))v_a$
and $z_b=e(g(x))z_a$.

With $R(X,Z)=(X,|Z|^2)$ on $\R^{l-1}\times\mathbb C$, the transition
germ from $a$ to $b$ is represented by
\[
 T_g(X,Z)=(X,e(g(R(X,Z)))Z).
\]
Locally one fixed $T_g$ works at all nearby source points,
as required by the germ topology. These maps preserve $R$, so phases
add and $T_{-g}$ is the inverse.
Changing $c$ by an integer changes $g$ by an integer on an ambient
neighborhood, since common weights sum to one there. On a triple
overlap the sum of the signed $N_j$ is the same integer for every
common index. All discarded weights vanish near the point. Thus
the cocycle law holds as germs, even at $Z=0$.

For $0\le t\le1$ replace the derivative by the linear map at $(X,Z)$
\[
 (U,V)\longmapsto
 \bigl(U,e(g(R))\bigl[V+t\,2\pi i Z\,dg_R(DR(U,V))\bigr]\bigr).
\]
Here $DR(U,V)=(U,2\operatorname{Re}(\overline ZV))$. The extra
summand is tangent to the rotation orbit, so applying $DR$ at the
new point gives the old $DR$. Consequently these maps compose by
addition of phases for each $t$ and have inverses. They preserve
orientation by continuity from $t=0$. The locally defined cocycles
are numerable by paracompactness of $\mathbb{CP}^l$.
At $t=1$ they give the derivative bundle, and at $t=0$ the frame
relation for $v_a$ identifies the bundle with the stated oriented sum.
\end{proof}

\begin{lemma}\label{det}
Let $n\ge2$ and $t>0$. Suppose that
\begin{enumerate}
\item if $n$ is even then $t-n$ is not divisible by four,
\item if $t=4d$ then $\lfloor5d/2\rfloor\le n$, equivalently $5d\le 2n+1$.
\end{enumerate}
For every abelian group $C$ and every $r$ the map
$\nu_r^*:H^t(B;C)\to H^t(B\Gamma_n^{r,+};C)$ is injective.
\end{lemma}
\begin{proof}
It suffices to treat the smooth case. The map of smooth germs to
$C^r$ germs preserves derivatives. It is continuous since the inverse
image of a local germ section is open by local agreement.

The space $B$ has finite type, mod-two cohomology
$\mathbb F_2[w_2,\ldots,w_n]$ and integral homology torsion killed
by two, by the classical cohomology calculation
\cite[Chs.~6, 7 and 9]{BCM} and universal coefficients.
The group $V$ of diagonal signs of determinant one lifts by its
linear germs at the origin. Restriction to $BV$ sends $w_i$ to
the $i$th elementary symmetric polynomial $\sigma_i$ in the line
characters $x_1,\ldots,x_n$, subject to $\sigma_1=0$. To see injectivity,
suppose $P(\sigma_2,\ldots,\sigma_n)=\sigma_1 Q$ before
quotienting. Cancellation shows that $Q$ is symmetric. Independence
of the elementary symmetric polynomials then gives $P=0$.
Thus $BV\to B$ is onto on mod-two homology. The integral torsion
subgroup is exactly the kernel of multiplication by two on $H_*(B)$.
It is therefore the image of the Bockstein from the sequence
$0\to\Z\xrightarrow{2}\Z\to\mathbb F_2\to0$. Choose a basis of
this subgroup over $\mathbb F_2$.
Lift its mod-two antecedent to $BV$ and take the Bockstein there.
These lifts have order two, so they give a homomorphism lifting
the torsion subgroup in each degree.

In degree $t$ the rational cohomology has only Pontryagin monomials.
An odd power of the Euler class would require $t-n$ divisible by
four, and in even rank $e_n^2=p_{n/2}$. Thus only $t=4d$ requires
free generators. Then $d\le\lfloor n/2\rfloor$. For a partition
$\lambda$ of $d$ take the sum of the real tautological planes from
the factors of $\prod_i\mathbb{CP}^{2\lambda_i}$, padded with
trivial directions to rank $n$. This sum lifts by taking products
of Haefliger structures. A part one needs two directions since
$F_2$ is three-connected and $\mathbb{CP}^2$ has dimension four.
Larger parts need $2\lambda_i+1$ by Lemma~\ref{project}. The total
cost is at most $2d+\lfloor d/2\rfloor\le n$.

Write $m_\mu$ for the monomial symmetric polynomial summing the
distinct permutations of the exponents $\mu$, padded with zeros.
Express it integrally in elementary symmetric polynomials and
substitute $p_j$ for $\sigma_j$. On the preceding test bundle the
variables become the squares of the first Chern classes of the
lines, together with zeros. The product has torsion-free cohomology, so the Whitney formula
is integral here. The characteristic number is exactly
$\delta_{\lambda\mu}$ by the top monomial of the product. Since the
number of partitions is the rational rank, these integral evaluations
give a basis modulo torsion.

Thus $\nu_\infty$ is onto on integral $H_t$, which suffices for
the $\operatorname{Hom}$ term of universal coefficients. In degree
$t-1$ restriction to torsion induces an isomorphism on
$\operatorname{Ext}^1(-,C)$ for $H_{t-1}(B)$ since the quotient by torsion
is free abelian. The torsion lift therefore gives injectivity on
the $\operatorname{Ext}^1$ term. Exactness proves the assertion.
\end{proof}

\begin{lemma}\label{lift}
If $F_n^r$ is $(t-2)$-connected, $t\ge4$, and $\nu_r^*$ is injective
in degree $t$ with all constant coefficients, every oriented real
$n$-plane bundle over a CW complex of dimension at most $t$ lifts
through $\nu_r$. In particular this holds for $r=\infty$ and $t=n+3$.
\end{lemma}
\begin{proof}
Replace $\nu_r$ by a fibration. Its first possible section obstruction
lies in $H^t(B;\pi_{t-1}F_n^r)$, with constant coefficients since
$B$ is simply connected. Its pullback along $\nu_r$ vanishes by the
diagonal section. Here one may pull back to a CW approximation of
$B\Gamma_n^{r,+}$ and use naturality in singular cohomology.
Injectivity gives zero already on
$B$. This gives a section on the $t$-skeleton and the claim follows
by cellular approximation.

For $t=n+3$ use classical smooth connectivity
\cite[Theorem~2]{Mather}. Rank one is immediate from contractibility
of $B$. For $n\ge2$ the first condition of Lemma~\ref{det} holds,
and $n+3=4d$ implies $d\ge2$ and $5d\le8d-5=2n+1$.
\end{proof}

In the smooth case this shows that the transgression in
\cite[Remark~2.2]{Nar} vanishes even integrally. Indeed inclusion
of the $(n+3)$-skeleton is onto on $H_{n+3}(B)$ and lifts, so
the entire bottom entry survives. This consequence of
\cite[Theorem~1.2]{K} addresses a possible free summand for
$n\equiv1\pmod4$ and the two-primary torsion in general. Nariman
relates this question
to the Hurder--Vogt frame orbit \cite[Question~9.2]{NY}. We need
no null-homotopy of that orbit.

\section{A single lift over the three-skeleton}\label{sec:lift}
Use the compact-open topology on mapping spaces and numerable
universal bundles.
For the classical comparison see \cite{Thurston,McDuff}.
Write $\gamma_n$ for the universal oriented $n$-plane bundle. Let
$\TT_r=\Bun(TM,\nu_r^*\gamma_n)$ be the space of bundle maps
that are orientation-preserving isomorphisms on the fibers, with
the base map allowed to vary. The action is
$g\cdot u=u\circ D(g^{-1})$. The equivariant Mather--Thurston
theorem in the form of \cite[Theorem~2.2 and Corollary~2.4, pp.~673--675]{MT},
stated there for $C^r$ diffeomorphisms, gives a factorization
up to homotopy
\begin{equation}\label{eq:borel}
 BG_r^\delta \xrightarrow{\ \beta_r\ }
 \TT_r//G_r=EG_r\times_{G_r}\TT_r
 \xrightarrow{\ p_r\ } BG_r,
\end{equation}
over $BG_r$. The equivariant comparison on fibers
$\hofib(\eta_r)\to\TT_r$ induces an integral homology isomorphism
\cite[\S1.2.2]{Stable}. In the range used here $F_n^r$ is at least
$(n+1)$-connected, so $\TT_r$ is simply connected by the calculation
in Lemma~\ref{edge}. Comparison of the Serre spectral sequences gives
homology isomorphisms for $\beta_r$ with any local system pulled back
from $BG_r$.

To pass from the full group $D=\Diff^r_+(M)$ in the
cited statement to the identity component $G_r$, consider the component
group $\Pi=\pi_0D$, which is discrete. Both group extensions, with and
without the discrete topology, give homotopy fiber sequences over
$B\Pi$. Thus $BG_r^\delta\simeq BG_r\times^h_{BD}BD^\delta$.
Restriction of the action pulls the Borel bundle back to the
corresponding bundle for $G_r$. The first arrow in \eqref{eq:borel}
is therefore obtained by homotopy base change. The fiberwise
homology isomorphism persists because the comparison on fibers is
unchanged.

\begin{lemma}\label{sec3}
Suppose every oriented $n$-plane bundle over a CW complex of
dimension at most $n+b$ lifts through $\nu_r$. For any CW complex
$K$ of dimension at most $b$, every map $K\to BG_r$ lifts up to
homotopy through $p_r$.
\end{lemma}
\begin{proof}
Let $P\to K$ be the principal right $G_r$-bundle classified by the
map and set $\pi:X=P\times_{G_r} M\to K$. Its vertical tangent bundle
is $T_\pi X=P\times_{G_r} TM\to X$, defined by the
continuous derivative action. The projection is a closed map with
compact fibers by local triviality and compactness of $M$. Hence
$X$ is paracompact, as $K$ is paracompact, and its bundles are numerable.

The total space $X$ has the homotopy type of a CW complex of
dimension at most $n+b$. To see this, filter by the inverse images
of the skeleta. At a stage of dimension $a$ the characteristic disks
trivialize the bundle. The attaching pairs are copies of
$(D^a\times M,S^{a-1}\times M)$. This description works for arbitrary
sets of cells. Indeed the quotient diagram for the base pulls back
to a quotient diagram in each bundle chart, since restriction to an
open subset preserves quotient maps and product with the compact
manifold $M$ preserves them. These diagrams give the attachment
globally. The boundary inclusions are cofibrations, so the pushouts
are homotopy pushouts. Give $M$ a finite $n$-dimensional CW structure.
Inductively replace the preceding stage by its CW model and use
cellular approximation on the attaching maps. The relative cells
have dimension at most $a+n$, as asserted.

Apply the lifting hypothesis to the pullback of $T_\pi X$ to this model and
transport the result along a homotopy inverse. Classification of
oriented bundles gives a bundle isomorphism from $T_\pi X$ to
$c^*\nu_r^*\gamma_n$ for some $c:X\to B\Gamma_n^{r,+}$.
Restrict it to the fibers in bundle charts. The compact-open
exponential law applies because $TM$ is locally compact Hausdorff
\cite[Lemma~3.3]{KM}. Thus the restrictions vary continuously
as maps to $\TT_r$.
If local sections of $P$ satisfy $\sigma_V=\sigma_U g_{UV}$,
the resulting maps satisfy $u_V=u_U\circ Dg_{UV}$. Consequently
$[\sigma_V,u_V]=[\sigma_U,u_U]$ in $P\times_{G_r}\TT_r$.
This is the required section.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Let $j:K\to BG$ be the inclusion of the entire three-skeleton of
a CW model. Apply Lemma~\ref{lift} with $t=n+3$.
Let $u:K\to\TT_\infty//G$ be one lift from
Lemma~\ref{sec3}. For any $\LL$, cellular chains with local coefficients
show that $j_*$ is onto in degree three and an isomorphism in degree
two. Fix the homotopy $p_\infty u\simeq j$ to identify coefficients.
The equality $(p_\infty)_*u_*=j_*$ proves surjectivity in degree
three, by \eqref{eq:borel}. In degree two a right inverse is
\begin{equation}\label{eq:right}
  (\beta_\infty)_*^{-1}\,u_*\,j_*^{-1}.
\end{equation}
This works functorially in $\LL$ once the lift has been chosen.
We claim no canonical choice. Separate lifts on finite subcomplexes
would suffice for surjectivity but would not supply \eqref{eq:right}.
No section of $\eta$ is asserted.

For finite $r$ the inclusion $G\to G_r$ is a homotopy equivalence of
spaces by smooth approximation \cite[Lemma~1.6]{KM}, restricted to
the indicated components. It induces a weak equivalence on classifying
spaces, using singular models. In the commutative square
\begin{equation}\label{eq:square}
\begin{array}{ccc}
 BG^\delta &\xrightarrow{\eta}& BG\\
 \downarrow a_r && \downarrow b_r\\
 BG_r^\delta &\xrightarrow{\eta_r}& BG_r
\end{array}
\end{equation}
use the pullbacks of the local system on the lower right.
Surjectivity passes down the square. Composing \eqref{eq:right}
with $(b_r)_*^{-1}$ on the right and $(a_r)_*$ on the left gives
the splitting. This argument includes the critical order $r=n+1$.
\end{proof}

\begin{cor}\label{bord}
Every smooth oriented $M$-bundle with group $G$ over a closed
oriented three-manifold is bordant as a $G$-bundle to a flat one.
\end{cor}
\begin{proof}
The fundamental class gives a natural isomorphism
$\Omega^{\mathrm{SO}}_3(Y)\to H_3(Y)$ by the bordism spectral
sequence, since the positive coefficient groups through degree three
vanish. Apply Theorem~\ref{A} to the two classifying spaces.
The base at the flat end of the bordism may change. The bordism is
represented by an oriented smooth four-manifold with a principal
$G$-bundle extending the boundary bundles.
\end{proof}

\section{The first possible kernel}
The following calculation keeps the obstruction group separate from
the differential that can reduce it.

\begin{lemma}\label{edge}
Let $s\ge2$ and suppose $F_n^r$ is $(n+s-1)$-connected. Set
$A=\pi_{n+s}(F_n^r)$. For a local system $\LL$ on $BG_r$ with
stalk $L$, write $H_j^\delta=H_j(BG_r^\delta;\eta_r^*\LL)$
and $H_j=H_j(BG_r;\LL)$. Comparison is an isomorphism for $j<s$,
and there is an exact sequence
\begin{equation}\label{seq}
 H_{s+1}^\delta\longrightarrow H_{s+1}
 \xrightarrow{d_{s+1}} A\otimes_{\Z}L_{\pi_0G_r}
 \longrightarrow H_s^\delta\longrightarrow H_s\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
Local oriented frames identify $\TT_r$ with the section space of
a bundle over $M$ whose fiber is the oriented frame space of
$\nu_r^*\gamma_n$. The latter models $F_n^r$ by pulling back the
universal frame bundle. The structure group $\GL_n^+(\R)$ is
connected, hence its action on $A$ is trivial. Sections exist, and
a family on $S^{j-1}$ extends over $D^j$ for $1\le j\le s$.
Indeed the relative cells over $M\times(D^j,S^{j-1})$ have
dimension at most $n+s$. Thus $\TT_r$ is $(s-1)$-connected.

Choose a reference section. The primary difference class of an
$s$-sphere of sections from the constant family gives
\[
  \pi_s(\TT_r)\ \cong\
  H^{n+s}(M\times S^s,M\times\{*\};A)
  \ \cong\ H^n(M;A)\ \cong\ A .
\]
For the first isomorphism, the families can be made equal on the
relative $(n+s-1)$-skeleton by connectivity. Changes on the top
cells realize every cochain with values in $A$. Changing the lower
homotopy changes the difference by a coboundary, with no higher
obstruction. Pinching the parameter sphere gives addition.
The last isomorphism is evaluation on the orientation class.

This calculation is invariant under $G_r$. Transport of the reference
section along a path preserves the difference class by applying
naturality to a cylinder. Such transport is unambiguous by simple
connectivity. In the action by precomposition, the derivative changes
oriented frames and therefore acts trivially on the coefficients.
The remaining pullback by the inverse diffeomorphism preserves
evaluation on $[M]$. This proves triviality even on components
outside the identity component.

By Hurewicz, $H_s(\TT_r)=A$. With coefficients in the stalk $L$,
the universal coefficient theorem gives $H_s(\TT_r;L)=A\otimes L$
and zero in degrees $1,\ldots,s-1$. In the homology Serre spectral
sequence of $p_r$ with coefficients from the base, the entry $(0,s)$
on page two is therefore
$(A\otimes L)_{\pi_0 G_r}=A\otimes L_{\pi_0G_r}$.
The only possible incoming differential to this entry is from
$(s+1,0)$ on page $s+1$. None leaves it. The bottom row through
column $s$ survives, and in column $s+1$ the surviving subgroup
is the image of the edge map. The resulting filtration in total
degree $s$ and \eqref{eq:borel} give \eqref{seq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Classical smooth connectivity \cite{Thurston,Mather} allows
$s=2$. By Theorem~\ref{A} the first map in \eqref{seq} is onto,
so $d_3=0$. Formula~\eqref{eq:right} splits the resulting sequence.
\end{proof}

By \cite[Theorem~2]{Mather}, the identical proof gives
Theorem~\ref{B} with $G_r$ and $F_n^r$ for finite $r\ne n+1$,
using the splitting of Theorem~\ref{A}.
At the critical order the same conclusion follows if $F_n^r$ is
$(n+1)$-connected. The vanishing of the differential
alone cannot imply injectivity. Already the product projection
$K(A,2)\times Y\to Y$ has a section for every abelian group $A$
and has degree-two kernel $A$ for connected $Y$.

\section{Conditional consequences of framed connectivity}\label{sec:conditional}
In this section $n\ge2$. To specify exactly which external statements
enter, we use the following two hypotheses from the public research
draft \cite[Theorems A and B]{Shin}.
\begin{itemize}
\item[(S)] $F_n$ is $2n$-connected.
\item[(F)] For an integer $2\le r<\infty$ put
\[
 s=s(n,r)=\max\{2,\lceil n/(r-1)\rceil\}.
\]
Then $F_n^r$ is $(n+s-1)$-connected and
$\dim_{\Q}(\pi_{n+s}(F_n^r)\otimes\Q)=2^{\aleph_0}$.
\end{itemize}
In particular \textup{(F)} at $r=n+1$ includes the
$(n+1)$-connectivity missing from the classical theorem. Neither
hypothesis is used for Theorems~\ref{A} and~\ref{B}.

\begin{mainprop}[Classical consequence of \textup{(S)}]\label{C}
Assume \textup{(S)}. In the smooth case comparison is an isomorphism
through degree $n$ and a surjection in degree $n+1$. In particular
the answer to Nariman's smooth $H_2$ question is affirmative.
\end{mainprop}
\begin{proof}
Apply Lemma~\ref{edge} with $s=n+1$. This implication is the
classical Mather--Thurston consequence of smooth connectivity,
also described in \cite[Conjecture~1.2]{Nar}.
\end{proof}

\begin{mainthm}[First failure under \textup{(F)}]\label{D}
Assume \textup{(F)} for $2\le r<\infty$. The first degree in
which integral comparison fails to be an isomorphism is $s=s(n,r)$.
In this degree the kernel has rational dimension $2^{\aleph_0}$.
If in addition \textup{(S)} holds, there is a splitting
\begin{equation}\label{eq:finite}
 H_s(BG_r^\delta)\ \cong\ H_s(BG_r)\oplus\pi_{n+s}(F_n^r)
\end{equation}
in which comparison is projection. For $s=2$ the splitting also
holds without \textup{(S)}.
\end{mainthm}
\begin{proof}
By \textup{(F)}, Lemma~\ref{edge} identifies the kernel in degree $s$
with $\pi_{n+s}(F_n^r)/\operatorname{im}d_{s+1}$. The image
is countable. Indeed $G_r$ is a retract of an open subset of the
separable Banach space $C^r(M,\R^N)$: embed $M$ in $\R^N$, use a
tubular retraction on maps and take the inverse image of the open
set $G_r$ in $C^r(M,M)$. The components in question are open by
local path connectivity. The open subset admits a countable cover
by balls with convex finite intersections. The nerve lemma
gives countable integral homology, also for every finite power of
$G_r$ by the same argument. The Banach manifold $G_r$ is well
pointed by a local chart at the identity, so the fat bar construction
models $BG_r$. Its filtration, with first page
$H_j(G_r^i)$ in bidegree $(i,j)$ for the fat realization, gives
countable $H_{s+1}(BG_r)$. Quotienting a group of rational rank
$2^{\aleph_0}$ by a countable subgroup preserves that rank.
This proves the first two assertions.

Now assume \textup{(S)}. Since $s\le n$,
Proposition~\ref{C} gives smooth surjectivity in degree $s+1$,
including $s=n$. Square~\eqref{eq:square} gives the same surjectivity
at order $r$, killing $d_{s+1}$. In degree $s$, a right inverse is
\[
 (a_r)_*\,(\eta_*)^{-1}\,(b_r)_*^{-1}.
\]
For $s=2$ we can instead use Theorem~\ref{A} for both surjectivity and splitting.
\end{proof}

In particular the comparison on integral $H_2$ for finite $r\ge2$
under \textup{(F)} alone is injective precisely when
\[
                      n>2(r-1).
\]
Indeed $s>2$ gives the isomorphism by Lemma~\ref{edge}, and $s=2$
gives a nonzero kernel by Theorem~\ref{D}. In low regularity,
unconditional comparison isomorphisms are due to Tsuboi
\cite{Tsu85}; see \cite[\S1.2]{Nar} for the range and its application
to degree two. At $r=1$ the contractibility theorem of Tsuboi \cite{Tsu} for $F_n^1$ and Mather--Thurston
give isomorphisms in all degrees. In dimension two this separates the two
endpoints $1,\infty$ from every intermediate integer order,
assuming \textup{(S)} and \textup{(F)}. No fractional regularity is
considered.

\subsection*{When the finite-order hypothesis suffices}

One can often remove \textup{(S)} even when $s>2$. This gives
a test of how much of the smooth result is needed for the splitting.

\begin{cor}[Splitting under \textup{(F)}]\label{unsmooth}
Under \textup{(F)} alone the splitting \eqref{eq:finite}
holds if $n$ is odd or $s\not\equiv3\pmod4$.
\end{cor}
\begin{proof}
Put $t=n+s+1$. Then $t-n=s+1$, so condition (1) of
Lemma~\ref{det} holds by hypothesis. Condition (2) is automatic
for $r=2$, since $t=2n+1$, and also for $n=2$, since $t=5$.
For $r\ge3$ and $n\ge3$, if $t=4d$ then
\[
  4d\le n+\lceil n/2\rceil+1\le(3n+3)/2.
\]
For $n\ge7$ this gives $5d\le2n+1$. For $3\le n\le6$ take
integer parts of $(n+\lceil n/2\rceil+1)/4$ to get the same bound.
By \textup{(F)} the fiber is $(t-2)$-connected. Thus
Lemmas~\ref{det} and~\ref{lift} give the lifting assertion in
dimension $t$.
Apply Lemma~\ref{sec3} with $b=s+1$ to the $(s+1)$-skeleton
of $BG_r$. As in
\eqref{eq:right}, the resulting section in the Borel model gives
surjectivity in degree $s+1$ and a splitting in degree $s$.
Lemma~\ref{edge} finishes the proof.
\end{proof}

\paragraph{Examples at order three.}
The table lists sufficient hypotheses for the integral decomposition
\eqref{eq:finite}. In every row \textup{(F)} alone determines $s$ and
the rational rank of the kernel.
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
Dimension $n$ & First failure $s$ & Kernel in \eqref{eq:finite}
 & Hypotheses for splitting \\
\midrule
$2$  & $2$ & $\pi_4(F_2^3)$    & (F) \\
$6$  & $3$ & $\pi_9(F_6^3)$    & (F) and (S) \\
$7$  & $4$ & $\pi_{11}(F_7^3)$ & (F) \\
$10$ & $5$ & $\pi_{15}(F_{10}^3)$ & (F) \\
\bottomrule
\end{tabular}
\end{center}
In dimension six the degree-ten monomial $e_6p_1$ lies outside
the projective tests. Whether the extra hypothesis can be dropped
from this argument is left open. In dimensions seven and ten the
largest rank cost in Lemma~\ref{det} is exactly the available rank.

\end{document}